\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\conv}{\operatorname{conv}}

\newcommand{\R}{\mathbb R}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\title[A counterexample to Gori's conjecture]{A counterexample to Gori's conjecture
on the convex hull of connected segments}
\begin{abstract}
We exhibit seven prescribed lengths in four-dimensional
Euclidean space for which a connected polygonal path has
strictly greater convex hull volume than every injective
convex polygonal curve supported by segments of the given
lengths. This refutes Conjecture 1.9 of Gori. Nine supporting
tetrahedra certify a lower bound. For the upper bound we
project perpendicular to a long segment and estimate a signed
sum of three-dimensional determinants by five completions of
squares. The example gives counterexamples for every
$d\ge4$ and every $n\ge d+3$.
\end{abstract}
\maketitle

\section{The problem and the example}
Let $M(d,n;L)$ be the maximum $d$-dimensional volume of the
convex hull of a connected union of $n$ segments of prescribed
positive lengths $L$, allowing permutations. Gori
\cite[Conjecture 1.9]{G} asks whether some maximizing union
is the support of an injective nonnegative convex polygonal
curve. This means that the affine determinants of its vertices
taken $d+1$ at a time in order are all nonnegative and at least
one is positive. Reflection allows the opposite sign.
See also \cite[Section II.4]{K}.

\begin{theorem}\label{main}
For $d=4$, $n=7$ and any real $t\ge 200000$, the lengths
\begin{equation}\label{lengths}
   \sqrt{595},\quad \sqrt{2417},\quad \sqrt{56},\quad
   \sqrt{2421},\quad t,\quad \sqrt{586},\quad 106
\end{equation}
give a counterexample to Gori's conjecture.
\end{theorem}

Write $V_d=d!\,\mathrm{vol}_d$ for normalized volume.
Take the seven successive segments of the following eight
points in the displayed order.
\[
\begin{array}{c|rrrr}
 i&x&y&z&w\\\hline
 0&0&0&0&0\\
 1&-9&-17&15&0\\
 2&-5&-66&15&0\\
 3&-7&-72&11&0\\
 4&-3&-89&-35&0\\
 5&-3&-89&-35&t\\
 6&6&-97&-14&t\\
 7&112&-97&-14&t
\end{array}
\]
The steps have lengths \eqref{lengths} by subtraction.
We prove that the hull of this path has $V_4\ge807062t$,
whereas every admissible convex curve has hull satisfying
\[
                   V_4<806900t+29827500 .
\]
At $t=200000$ these bounds are $161412400000$ and
$161409827500$ respectively. In ordinary volume the gap
exceeds $214375/2$. No determination of the actual maximum
is needed.

\section{A lower bound from nine faces}
Write $p_i$ for the points. It suffices to work at $t=1$,
since changing the fourth coordinate by a positive factor
multiplies all four-volumes by that factor. For an increasing
quadruple $a,b,c,d$ put
\[
 [abcd;j]=\det(p_b-p_a,p_c-p_a,p_d-p_a,p_j-p_a).
\]
The columns following the quadruple in the table are these
determinants for the four omitted indices $j$ in increasing
order. The first is always for $j=0$.
\[
\begin{array}{c|rrrr}
\toprule
 abcd & \multicolumn{4}{c}{[abcd;j]}\\\midrule
 1236&-3866&-6124&-926&-20776\\
 1267&-77910&-20776&-259700&-109074\\
 1345&-20660&-6124&-25456&-286428\\
 1356&-19194&-926&-25456&-125822\\
 2347&6958&6124&26002&22048\\
 2367&-37524&-20776&-22048&-16748\\
 3456&-42262&-25456&-3954&-76850\\
 3467&-370894&-260972&-22048&-76850\\
 4567&-227794&-202672&-93598&-76850\\\bottomrule
\end{array}
\]
Every row has a strict common sign, so the four points
span a tetrahedral facet. Coning these facets from $p_0$
gives simplices inside the hull with disjoint interiors.
Indeed a ray from $p_0$ through the relative interior of
one such facet exits the hull there. The absolute values
in the first numerical column sum to $807062$, proving
the lower bound.

\section{A signed bound in three dimensions}
Put $(w_1,\ldots,w_6)=(13,30,4,30,13,100)$ and
\[
 m=\frac13\left(\frac{595}{13}+\frac{2417}{30}
 +\frac{56}{4}+\frac{2421}{30}+\frac{586}{13}
 +\frac{11236}{100}\right)=\frac{369011}{2925}.
\]

\begin{lemma}\label{signed}
Let $v_1,\ldots,v_6$ be vectors in $\R^3$ in any order,
each bounded in norm by its corresponding short length
in \eqref{lengths}. Then
\[
          \left|\sum_{i<j<k}\det(v_i,v_j,v_k)\right|<806900 .
\]
\end{lemma}
\begin{proof}
Assign each vector the weight corresponding to its length
bound, in the order displayed above for the six short
lengths. The energy $\sum_i \|v_i\|^2/w_i$ with weights
carried along in the given order is at most $3m$.

We may put the weights in the displayed order while
preserving the energy and the signed sum. For adjacent
vectors $v,u$ with weights $a,b$, replace them by
\[
 v'=v+\tau(v+u),\qquad u'=u-\tau(v+u),\qquad
 \tau=(b-a)/(a+b)
\]
and give them weights $b,a$ respectively. Direct expansion
gives
\[
 \frac{\|v'\|^2}{b}+\frac{\|u'\|^2}{a}
 =\frac{\|v\|^2}{a}+\frac{\|u\|^2}{b}.
\]
Their sum and exterior product are unchanged, so all terms
using exactly one of the pair are preserved in sum and all
terms using both are preserved individually. Adjacent swaps
suffice. Individual length bounds are no longer needed.

Choose orthonormal coordinates with the sum of the vectors
along the first axis, choosing any axes if it is zero.
Write $v_i=(x_i,y_i,z_i)$ and $p_i=(y_i,z_i)$. Then
$\sum p_i=0$. Put
\[
 X=\sum_i x_i^2/w_i,\qquad P=\sum_i\|p_i\|^2/w_i,
 \qquad A=\sum_{i<j}\det(p_i,p_j).
\]
The signed sum in these coordinates is $(\sum_i x_i)A$.
Indeed it is the scalar product of $\sum_i v_i$ with
$\sum_{j<k}v_j\times v_k$, by the signs $+,-,+$ on each
increasing triple. Weighted Cauchy--Schwarz gives
$(\sum_i x_i)^2\le190X$.

We claim $2|A|\le rP$ with $r=4131/100$. Eliminate $p_6$
by the zero sum. All its contributions to $A$ sum to zero,
and its contribution to $rP$ is
$b_0\|p_1+\cdots+p_5\|^2$ with $b_0=r/100$.
For $i=1,\ldots,5$ set
\[
 d_i=r/w_i+b_{i-1},\qquad
 b_i=b_{i-1}-(1+b_{i-1}^2)/d_i .
\]
The five pivots $d_i$ are positive. In order they are
\begin{gather*}
 \frac{466803}{130000},\quad
 \frac{683439341}{466803000},\quad
 \frac{2658957624459}{273375736400},\\
 \frac{1690887809333113}{2658957624459000},\qquad
 \frac{102623608543041}{219815415213304690}.
\end{gather*}
At step $i$ put $p=p_i$, $q=\sum_{i<j\le5}p_j$,
$b=b_{i-1}$, and $J(q_1,q_2)=(q_2,-q_1)$. We have
\begin{align*}
 \frac r{w_i}\|p\|^2+b\|p+q\|^2-2\det(p,q)
  &=d_i\left\|p+\frac{bq-Jq}{d_i}\right\|^2
     +b_i\|q\|^2.
\end{align*}
Iterating proves $rP-2A\ge0$, since the last $q$ vanishes.
Reflection in the plane gives the other sign.

Finally $XP^2\le4m^3$ by arithmetic-geometric mean on
$X,P/2,P/2$. The square of the signed sum is at most
\[
       190Xr^2 P^2/4\le 190r^2m^3<806900^2,
\]
the last inequality by integer multiplication.
\end{proof}

\section{Comparison with every convex support}
For a nonnegative convex polygonal curve with ordered steps
$u_1,\ldots,u_N$ in $\R^d$, Nudel'man's formula
\cite[Theorem 1.3]{G} gives
\begin{equation}\label{arc}
          V_d(\conv\Gamma)=
          \sum_{i_1<\cdots<i_d}\det(u_{i_1},\ldots,u_{i_d}).
\end{equation}
If the curve is injective and its image is a union of the
prescribed segments, we may use one step per prescribed
length, each of at most that length, in some order.
Here is the justification even when overlaps are allowed.
The parametrization is a homeomorphism onto the image.
Each prescribed segment corresponds to a closed subinterval
traversed monotonically along a line. Starting at the left
endpoint choose a covering interval reaching farthest right,
then repeat from its right endpoint. Finiteness and coverage
ensure progress until the final endpoint. This uses each
chosen interval only once. Each resulting subarc is a
straight segment bounded by the corresponding length.
Refining the original partition along a straight piece
leaves the signed sum unchanged by multilinearity, as does
combining successive collinear pieces. Thus the new list
gives the same sum. Insert zero vectors for unused lengths.

\begin{proof}[Proof of Theorem~\ref{main}]
Take such a list in dimension four and distinguish the step
of length at most $t$. Terms in \eqref{arc} omitting it have
sum at most
\[
       e_4(25,50,8,50,25,106)=29827500
\]
by Hadamard's inequality, where $e_j$ denotes the elementary
symmetric polynomial of degree $j$.

In all remaining determinants move the distinguished step
to the first slot. Each earlier short step contributes a
minus sign exactly when it occurs, so negate those short
steps once and for all. Project the six short steps onto
the orthogonal complement of the distinguished one.
The sum of the remaining terms is, up to a common sign,
the length of the distinguished step times the signed sum
of triples of the projected vectors. It vanishes if the
distinguished step is zero. Projection cannot increase
lengths. Lemma~\ref{signed} gives an upper bound $806900t$
for this part. Since $162t>29827500$ for $t\ge200000$,
the example beats every such support.
\end{proof}

\section{Larger dimensions and more segments}
\begin{theorem}\label{extension}
For every $d\ge4$ and $n\ge d+3$ there are positive lengths
for which no maximizing system is the support of an injective
convex polygonal curve.
\end{theorem}
\begin{proof}
First let $n=d+3$. Use the six short lengths of
\eqref{lengths} and $k=d-3$ copies of $t$. Starting with
the example, append $d-4$ successive steps of length $t$,
each perpendicular to the space so far in a new coordinate.
At every stage the new hull is a pyramid with height $t$.
Consequently its normalized volume is at least $807062t^k$.

For a convex support the terms in \eqref{arc} containing
all $k$ distinguished steps vanish if these are dependent.
Otherwise put them first in their relative order. For each
short step take the sign $(-1)^j$ with $j$ the number of
distinguished steps following it. Project the short steps
onto the three-dimensional orthogonal complement of the
distinguished span. The sum in question is their signed
triple sum times a common signed parallelotope volume of
absolute value at most $t^k$. It is bounded by $806900t^k$.
For $t\ge1$ the remaining terms have total absolute value at
most $\binom{d+3}{d}106^6 t^{k-1}$ by Hadamard's inequality.
Taking $t$ sufficiently large proves strict separation.

For $n>d+3$ append the extra segments of length $\epsilon>0$
to the constructed path. This cannot decrease hull volume.
In the convex bound the terms omitting the extra steps obey
the preceding estimates for any order. The other terms
contribute at most $\binom nd\epsilon\max(t,106)^{d-1}$
for $\epsilon\le1$. Choose $\epsilon$ small enough to
preserve the strict gap.
\end{proof}

The argument uses unequal lengths. It leaves the spatial
case and the general equal-length question separate. A
failure at prescribed lengths gives no sharp constant for
the problem with only the total length fixed.

\section{Verification}
The calculation can be checked directly from the two tables
and the pivot recursion. The accompanying \texttt{verify.py}
uses integers and fractions. The module
\texttt{Item20Refutation.lean} checks the signs, squared
lengths, normalized cone sum, exchange identities, planar
bound, signed determinant estimate in ordered coordinates
and final separation. The companion module
\texttt{Item20SignedOrder.lean} proves Lemma~\ref{signed} in
arbitrary coordinates and orders. It implements two plane
rotations and an induction on list permutations preserving
energy and the signed sum. The geometric interpretation,
the projection from four dimensions, the use
of \eqref{arc} and the extension remain written proofs.

\section*{Research provenance}
AI tools substantially assisted the exploration, writing, computations and
Lean formalization. The manuscript and the accompanying computational check
are available in the public research collection at
\url{https://github.com/pragyaangaur/discrete-geometry}; its archived version is
\href{https://doi.org/10.5281/zenodo.25339315}{10.5281/zenodo.25339315}.
The scope of the Lean verification is described above. Independent
mathematical review is pending.

\end{document}